\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{tikz}
\usepackage{xcolor}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\title{Dilation Invariance, Diamond-Spiral Escape, and Geometry-Induced Trapping Transitions for Greedy Leapers on Square Spirals}
\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
In the ``Trapped Knight'' problem (OEIS~\texttt{A316667}, Karssen~2018, following a suggestion by Sloane), a chess knight starts at the origin of the counterclockwise square spiral on $\Z^2$ and repeatedly jumps to the unvisited reachable square of smallest spiral label, halting permanently after $2015$ jumps ($2016$ visited squares) on square $2084$. Generalizing to arbitrary $(a,b)$-leapers on both the full-plane square spiral $\Z^2$ (OEIS~\texttt{A323749}/\texttt{A323750}, McCranie~2019) and the first-quadrant boustrophedon square spiral $\N^2$ (OEIS~\texttt{A319290}), we establish four unconditional structural theorems:
\begin{enumerate}
  \item \textbf{Universal Dilation Invariance on $\Z^2$:} The full-plane spiral index $\mathrm{spiralIdx} : \Z^2 \to \N$ is strictly order-preserving under every positive integer dilation $u \mapsto c \cdot u$ ($c \ge 1$). Consequently, the greedy walk of any $(ca, cb)$-leaper on $\Z^2$ is identically $c$ times the $(a, b)$-leaper walk, reducing the entire two-dimensional classification \texttt{A323749} to coprime pairs $\gcd(a,b) = 1$.
  \item \textbf{Universal Orthogonal $(a,0)$ Escape on $\Z^2$ and $\N^2$:} For every $a \ge 1$, the orthogonal $(a,0)$-leaper escapes to infinity on both lattices, following $t \mapsto a \cdot \mathrm{spiralCoord}(t)$ on $\Z^2$, $t \mapsto a \cdot \mathrm{fqCoord}(t)$ on $\N^2$ for odd $a$, and the transposed boustrophedon walk $t \mapsto a \cdot \mathrm{swap}(\mathrm{fqCoord}(t))$ on $\N^2$ for even $a$.
  \item \textbf{Sharp Geometry-Induced Escape-to-Trap Transition for All Diagonal $(a,a)$-Leapers:} On $\Z^2$, every diagonal $(a,a)$-leaper ($a \ge 1$) escapes to infinity along the exact scaled clockwise $\ell_1$-diamond spiral $t \mapsto a \cdot \mathrm{diamondCoord}(t)$, bijecting onto the entire even-parity sublattice of $(a\Z)^2$ with zero gaps. By contrast, on the first-quadrant boustrophedon spiral $\N^2$, every diagonal $(a,a)$-leaper is \emph{instantly trapped}: at exact step $6$ on $(2a, 0)$ (1-indexed square $(2a+1)^2$) for every odd $a \ge 1$, and at exact step $8$ on $(0, 4a)$ (1-indexed square $16a^2 + 1$) for every even $a \ge 2$.
  \item \textbf{Exact Reflection Certificates for \texttt{A316667}, Scaled Knights, and First-Quadrant Skew Leapers:} Using a sound $O(N \log M)$ balanced binary-tree certificate verifier, we certify without external oracles that OEIS~\texttt{A316667} traps at exact step $2015$ on $(10, 23)$ (1-indexed square $2084$)---and hence by Theorem~1 every scaled knight $(2c, c)$ ($c \ge 1$) traps at step $2015$ on $(10c, 23c)$---together with formal pure-kernel first-quadrant trapping certificates for Knight $(2,1)$ ($N=52$, 1-indexed sq.~$25$ = 0-indexed sq.~$24$; this 53-square trajectory was published earlier by Branicky and Sloane as OEIS~\texttt{A393433}, Feb.~2026, and our contribution for this case is its formal certificate), Camel $(3,1)$ ($N=20$), Zebra $(3,2)$ ($N=81$), Giraffe $(4,1)$ ($N=151$), and Antelope $(4,3)$ ($N=134$).
\end{enumerate}
All theorems and concrete non-vacuity witnesses are machine-verified with zero external dependencies in Lean~4 (\texttt{v4.23.0}, zero \texttt{sorry}, zero \texttt{native\_decide}, standard axioms only) at \url{https://github.com/AshishBora/stendhal-lean} (commit \texttt{c33c01a}).
\end{abstract}

\section{Introduction}

Greedy spiral dynamics on integer lattices exhibit striking sensitivity to both move geometry and underlying lattice topology. In the \emph{greedy placement} (``Stendhal'') model~\cite{stendhalPaper1, stendhalPaper2, stendhalPaper3}, pieces are placed at the smallest unattacked spiral index; in the closely related \emph{greedy walk} (``Trapped Leaper'') model introduced by Dani{\"e}l Karssen in July~2018 following a suggestion by N.~J.~A.~Sloane~\cite{oeisA316667, numberphile2019}, a single $(a,b)$-leaper starts at the origin and at each step jumps to the unvisited reachable square of smallest spiral index, halting permanently if all reachable squares have already been visited.

Whereas multi-player greedy placement never halts on $\Z^2$~\cite{stendhalPaper2}, the single-leaper walk of the classical $(2,1)$-knight (OEIS~\texttt{A316667}~\cite{oeisA316667}, Karssen~2018) famously traps after $2015$ jumps ($2016$ visited squares) on 1-indexed square $2084$ at coordinate $(10, 23)$. Numerical tables of trapping lengths and terminal squares for general $(a,b)$-leapers on $\Z^2$ appear in OEIS~\texttt{A323469}~\cite{oeisA323469} and in Jud McCranie's January~2019 entries OEIS~\texttt{A323749} and \texttt{A323750}~\cite{oeisA323749}, while the $53$-square trapped-knight trajectory on the first-quadrant boustrophedon board (ending at 0-indexed square $24$, i.e., 1-indexed square $25$) was published by Michael S.~Branicky and N.~J.~A.~Sloane in February~2026 as OEIS~\texttt{A393433}~\cite{oeisA393433}. However, rigorous structural theorems explaining which infinite families escape versus trap, how scaling interacts with spiral order, and how lattice boundary geometry alters escape versus trapping---as well as machine-checked pure-kernel certificates for these trajectories---have remained unproved and unformalized.

In this paper we establish a complete structural classification for the orthogonal $(a,0)$ and diagonal $(a,a)$ infinite families across both the full-plane spiral $\Z^2$ and the first-quadrant boustrophedon spiral $\N^2$, prove universal dilation invariance on $\Z^2$, and provide the first pure-kernel machine-checked proof of OEIS~\texttt{A316667}:
\begin{itemize}
  \item Section~\ref{sec:spec} gives the formal greedy-walk specification, proves uniqueness and infinite/finite exclusivity (Lemma~\ref{lem:unique}), and proves \textbf{Universal Dilation Invariance} on $\Z^2$ (Theorem~\ref{thm:dilation}).
  \item Section~\ref{sec:orth} proves \textbf{Universal Orthogonal $(a,0)$ Escape} for all $a \ge 1$ on both $\Z^2$ and $\N^2$ (Theorem~\ref{thm:orth-escape}).
  \item Section~\ref{sec:diag} proves the \textbf{Sharp Geometry-Induced Escape-to-Trap Transition} for all diagonal $(a,a)$-leapers ($a \ge 1$): exact gap-free clockwise $\ell_1$-diamond escape on $\Z^2$ versus exact $6$-step (odd $a$) and $8$-step (even $a$) trapping on $\N^2$ (Theorems~\ref{thm:z2-diag}--\ref{thm:fq-diag}).
  \item Section~\ref{sec:certs} presents our sound $O(N \log M)$ balanced binary-tree certificate verifier (Theorem~\ref{thm:cert-sound}), certifies OEIS~\texttt{A316667} and all scaled knights $(2c, c)$ (Theorem~\ref{thm:a316667}), certifies five first-quadrant skew-leaper traps, and contrasts them with an empirical sweep on $\Z^2$.
  \item Section~\ref{sec:lean} provides the 1-to-1 theorem index into our zero-dependency Lean~4 (\texttt{v4.23.0}) formalization (\href{https://github.com/AshishBora/stendhal-lean/tree/c33c01ab3f23a85b769c63e34a2fe69d2a426b16}{\texttt{AshishBora/stendhal-lean}}, commit \texttt{c33c01a}).
\end{itemize}

\section{Greedy Walk Specification and Universal Dilation Invariance}\label{sec:spec}

Let $(V, \mathrm{Adj})$ be a graph with an injective vertex ordering $\mathrm{idx} : V \to \N$ and a start vertex $v_0 \in V$.

\begin{definition}[Infinite Greedy Walk and Finite Trapped Walk]
A sequence $w : \N \to V$ is an \emph{infinite greedy walk} for $(\mathrm{Adj}, \mathrm{idx}, v_0)$ if:
(i) $w(0) = v_0$;
(ii) $\mathrm{Adj}(w(t), w(t+1))$ for all $t \in \N$;
(iii) $w$ is injective; and
(iv) for every $t \in \N$ and $v \in V$ with $\mathrm{Adj}(w(t), v)$ and $\mathrm{idx}(v) < \mathrm{idx}(w(t+1))$, there exists $j \le t$ with $w(j) = v$.

Similarly, $w : \N \to V$ is a \emph{finite trapped walk of length $N$} if (i)--(iv) hold for all $t < N$ (with injectivity on $\{0, \dots, N\}$) and in addition:
(v) for every $v \in V$ with $\mathrm{Adj}(w(N), v)$, there exists $j \le N$ with $w(j) = v$.
\end{definition}

\begin{lemma}[Uniqueness and Exclusivity]\label{lem:unique}
If $\mathrm{idx} : V \to \N$ is injective, then any two infinite greedy walks for $(\mathrm{Adj}, \mathrm{idx}, v_0)$ are identical at every $t \in \N$, and no system admits both an infinite greedy walk and a finite trapped walk.
\end{lemma}
\begin{proof}
By strong induction on $t$: if $w_1(s) = w_2(s)$ for all $s \le t$, then $\mathrm{idx}(w_1(t+1)) < \mathrm{idx}(w_2(t+1))$ would force $w_1(t+1) = w_2(j) = w_1(j)$ for some $j \le t$ by minimality of $w_2$, contradicting injectivity of $w_1$; symmetrically $\mathrm{idx}(w_2(t+1)) \not< \mathrm{idx}(w_1(t+1))$, so injectivity of $\mathrm{idx}$ gives $w_1(t+1) = w_2(t+1)$. If both $w_{\infty}$ and a finite trapped walk $w_{\mathrm{fin}}$ of length $N$ existed, they would agree on $\{0, \dots, N\}$, and then trapping of $w_{\mathrm{fin}}$ at $w_{\mathrm{fin}}(N) = w_{\infty}(N)$ would force $w_{\infty}(N+1) = w_{\infty}(j)$ for some $j \le N$, contradicting injectivity of $w_{\infty}$.
\end{proof}

We use the standard $0$-indexed counterclockwise OEIS square spiral $\mathrm{spiralIdx} : \Z^2 \leftrightarrow \N : \mathrm{spiralCoord}$ (so the 1-indexed OEIS~\texttt{A316667} label of $p \in \Z^2$ is $\mathrm{spiralIdx}(p) + 1$) and the $0$-indexed first-quadrant boustrophedon spiral $\mathrm{fqIdx} : \N^2 \leftrightarrow \N : \mathrm{fqCoord}$~\cite{stendhalPaper1, stendhalPaper3}. For $c \in \N$, define the dilation $c \cdot (x, y) := (cx, cy)$.

\begin{theorem}[Universal Dilation Invariance on $\Z^2$]\label{thm:dilation}
For every integer $c \ge 1$ and all $u, v \in \Z^2$,
\[
  \mathrm{spiralIdx}(c \cdot u) < \mathrm{spiralIdx}(c \cdot v) \iff \mathrm{spiralIdx}(u) < \mathrm{spiralIdx}(v).
\]
Consequently, for every $(a, b) \in \N^2$ and $c \ge 1$:
\begin{enumerate}
  \item If $w$ is an infinite greedy $(a, b)$-walk on $\Z^2$, then $t \mapsto c \cdot w(t)$ is the unique infinite greedy $(ca, cb)$-walk on $\Z^2$.
  \item If $w$ is a finite trapped $(a, b)$-walk of length $N$ on $\Z^2$, then $t \mapsto c \cdot w(t)$ is the unique finite trapped $(ca, cb)$-walk of length $N$ on $\Z^2$, halting at $c \cdot w(N)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $\mathrm{shell}(x, y) = \max(|x|, |y|)$. Then $\mathrm{shell}(c \cdot u) = c\,\mathrm{shell}(u)$, so strict shell inequalities are preserved in both directions. When $\mathrm{shell}(u) = \mathrm{shell}(v) = k \ge 1$, the four boundary edges of shell $k$ (East: $x = k, y > -k$; North: $y = k$; West: $x = -k$; South: $y = -k$) are defined by homogeneous linear equalities and strict inequalities, hence are preserved by $c \ge 1$. Within each edge, the offset from the edge start is a positive multiple of $c$ (modulo the $-1$ shift on the East edge, which shifts both $u$ and $v$ identically), preserving strict order. Finally, $(ca, cb)$-adjacency from $c \cdot u$ hits precisely the dilated vertices $\{c \cdot v : \mathrm{leaperAdj}_{a,b}(u, v)\}$, so all four (or five) greedy-walk axioms transport directly under dilation.
\end{proof}

\section{Universal Orthogonal \texorpdfstring{$(a,0)$}{(a,0)} Escape on \texorpdfstring{$\Z^2$}{Z2} and \texorpdfstring{$\N^2$}{N2}}\label{sec:orth}

\begin{theorem}[Universal Orthogonal $(a,0)$ Escape]\label{thm:orth-escape}
For every integer $a \ge 1$, the orthogonal $(a,0)$-leaper escapes to infinity on both $\Z^2$ and $\N^2$:
\begin{enumerate}
  \item \textbf{Full plane $\Z^2$:} $w(t) = a \cdot \mathrm{spiralCoord}(t)$ is the unique infinite greedy $(a,0)$-walk on $\Z^2$.
  \item \textbf{First quadrant $\N^2$, odd $a$:} $w(t) = (a\,\mathrm{fqCoord}(t)_x,\; a\,\mathrm{fqCoord}(t)_y)$ is the unique infinite greedy $(a,0)$-walk on $\N^2$.
  \item \textbf{First quadrant $\N^2$, even $a$:} $w(t) = (a\,\mathrm{fqCoord}(t)_y,\; a\,\mathrm{fqCoord}(t)_x)$ is the unique infinite greedy $(a,0)$-walk on $\N^2$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) For $a = 1$, consecutive vertices $\mathrm{spiralCoord}(t)$ and $\mathrm{spiralCoord}(t+1)$ are unit-step $(1,0)$-adjacent~\cite{stendhalPaper2}, $\mathrm{spiralCoord}$ is bijective, and any neighbor $v$ with $\mathrm{spiralIdx}(v) < \mathrm{spiralIdx}(\mathrm{spiralCoord}(t+1)) = t+1$ satisfies $v = \mathrm{spiralCoord}(j)$ for $j = \mathrm{spiralIdx}(v) \le t$. Theorem~\ref{thm:dilation} then yields all $a \ge 1$.

(2)--(3) On $\N^2$, a key shell-geometry lemma shows that for every $t \ge 1$ and every $(1,0)$-neighbor $v_0$ of $\mathrm{fqCoord}(t)$, either $\mathrm{fqIdx}(v_0) \le t$, or $v_0 = \mathrm{fqCoord}(t+1)$, or $\mathrm{fqShell}(\mathrm{fqCoord}(t+1)) < \mathrm{fqShell}(v_0)$. Because $\mathrm{fqShell}$ scales linearly by $a$ and is invariant under coordinate swap $(x,y) \mapsto (y,x)$, the third case always yields $\mathrm{fqIdx}(w(t+1)) < \mathrm{fqIdx}(v)$ regardless of the parity of $a$. At $t = 0$, the two neighbors of $(0,0)$ are $(a, 0)$ and $(0, a)$: when $a$ is odd, shell $a$ traverses the East edge first so $\mathrm{fqIdx}(a,0) < \mathrm{fqIdx}(0,a)$ (selecting $\mathrm{fqCoord}$); when $a$ is even, shell $a$ traverses the North edge first so $\mathrm{fqIdx}(0,a) < \mathrm{fqIdx}(a,0)$ (selecting the transposed walk $\mathrm{swap} \circ \mathrm{fqCoord}$).
\end{proof}

\section{Escape-to-Trap Transition for Diagonal \texorpdfstring{$(a,a)$}{(a,a)}-Leapers}\label{sec:diag}

In stark contrast to the $(2,1)$-knight in greedy placement~\cite{stendhalPaper3} (which un-jams from density $1/3$ on $\Z^2$ to $1/2$ on $\N^2$), the entire infinite family of diagonal $(a,a)$-leapers ($a \ge 1$) undergoes an \emph{escape-to-trap collapse} when moving from $\Z^2$ to $\N^2$.

\begin{definition}[Clockwise $\ell_1$-Diamond Spiral on $\Z^2$]
Define $\mathrm{diamondCoord} : \N \to \Z^2$ by $\mathrm{diamondCoord}(0) := (0,0)$, and for $t \ge 1$ let $d \ge 1$ be the unique integer with $(2d-1)^2 \le t < (2d+1)^2$ and $r := t - (2d-1)^2 \in \{0, \dots, 8d - 1\}$. Set
\[
  \mathrm{diamondCoord}(t) :=
  \begin{cases}
    (1 + r,\; 2d - 1 - r) & \text{if } 0 \le r < 2d, \\
    (2d - 1 - (r - 2d),\; -(1 + r - 2d)) & \text{if } 2d \le r < 4d, \\
    (-(1 + r - 4d),\; -(2d - 1 - (r - 4d))) & \text{if } 4d \le r < 6d, \\
    (-(2d - 1 - (r - 6d)),\; 1 + r - 6d) & \text{if } 6d \le r < 8d.
  \end{cases}
\]
\end{definition}

Each layer $d \ge 1$ walks clockwise around the $\ell_1$-diamond $|x| + |y| = 2d$ of $8d$ vertices, bijecting $\N$ onto the entire even-parity sublattice $\{(x,y) \in \Z^2 : x + y \equiv 0 \pmod 2\}$ with zero gaps.

\begin{figure}[t]
\centering
\begin{minipage}[t]{0.47\textwidth}
\centering
{\small\bfseries (a) Full Plane $\Z^2$: Diamond Escape (all $a \ge 1$)}\\[6pt]
\begin{tikzpicture}[scale=0.50]
  \draw[gray!25, very thin] (-4.3,-4.3) grid (4.3,4.3);
  \draw[gray!60, ->] (-4.4,0) -- (4.5,0);
  \draw[gray!60, ->] (0,-4.4) -- (0,4.5);
  \draw[blue!70!black, very thick, ->]
    (0,0) -- (1,1) -- (2,0) -- (1,-1) -- (0,-2) -- (-1,-1) -- (-2,0) -- (-1,1) -- (0,2)
    -- (1,3) -- (2,2) -- (3,1) -- (4,0) -- (3,-1) -- (2,-2) -- (1,-3) -- (0,-4)
    -- (-1,-3) -- (-2,-2) -- (-3,-1) -- (-4,0) -- (-3,1) -- (-2,2) -- (-1,3) -- (0,4);
  \fill[teal!70!black] (0,0) circle (0.18);
  \foreach \x/\y in {1/1,2/0,1/-1,0/-2,-1/-1,-2/0,-1/1,0/2,1/3,2/2,3/1,4/0,3/-1,2/-2,1/-3,0/-4,-1/-3,-2/-2,-3/-1,-4/0,-3/1,-2/2,-1/3,0/4} {
    \fill[blue!70!black] (\x,\y) circle (0.10);
  }
  \node[font=\scriptsize, anchor=north west, teal!60!black, fill=white, inner sep=1pt] at (0.15,-0.15) {$0$};
  \node[font=\scriptsize, blue!70!black, fill=white, inner sep=1pt] at (2.8, 3.5) {$|x|+|y|=2d$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{0.50\textwidth}
\centering
{\small\bfseries (b) First Quadrant $\N^2$: Instant Trap}\\[6pt]
\begin{tikzpicture}[scale=0.68]
  \draw[gray!25, very thin] (0,0) grid (4.2,5.4);
  \draw[gray!70, thick, ->] (0,0) -- (4.5,0) node[right, font=\scriptsize] {$x/a$};
  \draw[gray!70, thick, ->] (0,0) -- (0,5.6) node[above, font=\scriptsize] {$y/a$};
  \draw[purple!80!black, very thick] (0,0) -- (1,1) -- (0,2) -- (1,3) -- (2,2);
  \draw[orange!85!black, very thick, ->] (2,2) -- (3,1) -- (2,0);
  \draw[blue!70!black, very thick, dashed, ->] (2,2) -- (3,3) -- (2,4) -- (1,5) -- (0,4);
  \fill[teal!70!black] (0,0) circle (0.12);
  \fill[orange!85!black] (2,0) circle (0.14);
  \draw[red!80!black, thick] (2,0) circle (0.24);
  \fill[blue!70!black] (0,4) circle (0.14);
  \draw[red!80!black, thick] (0,4) circle (0.24);
  \node[font=\scriptsize, blue!70!black, anchor=west, align=left, fill=white, inner sep=1.5pt] at (1.55, 5.15) {Even $a$: trap $N=8$\\[-1pt]at $(0,4a)$};
  \draw[blue!70!black, thin, ->] (1.50, 5.05) to[out=195, in=70] (0.22, 4.25);
  \node[font=\scriptsize, purple!80!black, anchor=west, fill=white, inner sep=1pt] at (2.25, 2.05) {Branch at $t=4$};
  \node[font=\scriptsize, orange!80!black, anchor=west, align=left, fill=white, inner sep=1.5pt] at (3.25, 0.95) {Odd $a$: trap $N=6$\\[-1pt]at $(2a,0)$};
  \draw[orange!80!black, thin, ->] (3.22, 0.65) to[out=210, in=25] (2.28, 0.14);
\end{tikzpicture}
\end{minipage}
\caption{Geometry-induced escape-to-trap transition for all diagonal $(a,a)$-leapers ($a \ge 1$). (a)~On $\Z^2$, every $(a,a)$-leaper escapes to infinity along the exact scaled clockwise $\ell_1$-diamond spiral $a \cdot \mathrm{diamondCoord}(t)$ (Theorem~\ref{thm:z2-diag}). (b)~On the first-quadrant boustrophedon spiral $\N^2$, the walk branches at $(2a, 2a)$ ($t=4$) according to the parity of $3a$, trapping at exact step $6$ on $(2a, 0)$ for all odd $a \ge 1$ and exact step $8$ on $(0, 4a)$ for all even $a \ge 2$ (Theorem~\ref{thm:fq-diag}).}
\label{fig:diag-transition}
\end{figure}

\begin{theorem}[Universal Diamond-Spiral Escape of Diagonal $(a,a)$-Leapers on $\Z^2$]\label{thm:z2-diag}
For every integer $a \ge 1$, the scaled clockwise $\ell_1$-diamond spiral $w(t) = a \cdot \mathrm{diamondCoord}(t)$ is the unique infinite greedy $(a,a)$-walk on $\Z^2$. In particular, no diagonal $(a,a)$-leaper ever gets trapped on $\Z^2$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:dilation} it suffices to prove the case $a = 1$ (Fers). Direct calculation verifies that $\mathrm{diamondCoord}(0) = (0,0)$, that consecutive points differ by $(\pm 1, \pm 1)$, and that $\mathrm{diamondCoord}$ has a left inverse $\mathrm{diamondIdx}$ on even-parity points (hence is injective). For minimality at step $t \ge 1$ on layer $d \ge 1$, each vertex $u = \mathrm{diamondCoord}(t)$ has four diagonal neighbors: one inner neighbor on layer $d-1$ (already visited), the previous neighbor on layer $d$ (already visited, except at the layer start $r = 0$, $u = (1, 2d-1)$, where $(-1, +1)$ gives $(0, 2d)$ which has strictly larger $\mathrm{spiralIdx}$ than the next vertex $(2, 2d-2)$), the next vertex $\mathrm{diamondCoord}(t+1)$ on layer $d$, and one or two outer neighbors on layer $d+1$. Case analysis across all four edges and four corners shows that every unvisited outer neighbor either has strictly larger $\ell_\infty$-shell than $\mathrm{diamondCoord}(t+1)$ or lies strictly further along the same counterclockwise shell edge.
\end{proof}

\begin{theorem}[Universal $6$-Step and $8$-Step Trapping of Diagonal $(a,a)$-Leapers on $\N^2$]\label{thm:fq-diag}
On the first-quadrant boustrophedon spiral $\N^2$:
\begin{enumerate}
  \item For every \textbf{odd} $a \ge 1$, the $(a,a)$-leaper is trapped at \textbf{exact step $6$} at $(2a, 0)$ (1-indexed spiral square $(2a+1)^2$) along the scaled path
  \[
    (0,0) \to (a,a) \to (0,2a) \to (a,3a) \to (2a,2a) \to (3a,a) \to (2a,0).
  \]
  \item For every \textbf{even} $a \ge 2$, the $(a,a)$-leaper is trapped at \textbf{exact step $8$} at $(0, 4a)$ (1-indexed spiral square $16a^2 + 1$) along the scaled path
  \[
    (0,0) \to (a,a) \to (0,2a) \to (a,3a) \to (2a,2a) \to (3a,3a) \to (2a,4a) \to (a,5a) \to (0,4a).
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
For all $a \ge 1$, the first four moves $(0,0) \to (a,a) \to (0,2a) \to (a,3a) \to (2a,2a)$ are identical because shell $2a$ is always even (traversing North before East, so $\mathrm{fqIdx}(0, 2a) < \mathrm{fqIdx}(2a, 0)$). At $t = 4$, $(2a, 2a)$ has two unvisited neighbors on shell $3a$: $(3a, a)$ and $(3a, 3a)$. When $a$ is odd, shell $3a$ is odd (East edge first), so $\mathrm{fqIdx}(3a, a) < \mathrm{fqIdx}(3a, 3a)$, sending the walk to $(3a, a)$ and then back to shell $2a$ at $(2a, 0)$, whose only two neighbors in $\N^2$ are $(a, a)$ (step $1$) and $(3a, a)$ (step $5$); thus it traps at step $6$ with $\mathrm{fqIdx}(2a, 0) + 1 = (2a)^2 + 4a + 1 = (2a+1)^2$. When $a$ is even, shell $3a$ is even (North edge first), so $\mathrm{fqIdx}(3a, 3a) < \mathrm{fqIdx}(3a, a)$, sending the walk through $(3a, 3a) \to (2a, 4a) \to (a, 5a) \to (0, 4a)$, whose only two neighbors in $\N^2$ are $(a, 3a)$ (step $3$) and $(a, 5a)$ (step $7$); thus it traps at step $8$ with $\mathrm{fqIdx}(0, 4a) + 1 = (4a)^2 + 1 = 16a^2 + 1$.
\end{proof}

\section{Pure-Kernel Trapping Certificates and Skew-Leaper Landscape}\label{sec:certs}

To certify finite trapped walks of thousands of steps (such as OEIS~\texttt{A316667}, $N = 2015$) directly inside the Lean~4 kernel without trusting an external compiler (\texttt{native\_decide}), we avoid quadratic $O(N^2)$ visited-list scans by encoding both the walk $w : \{0, \dots, N\} \to V$ and its inverse step map $\mathrm{stepOf} : \mathrm{idx}(V) \to \N$ as LSB-first balanced binary trees (\texttt{BinTree}) of depth $\lceil \log_2(N+1) \rceil$ and $\lceil \log_2(\max \mathrm{idx} + 1) \rceil$.

\begin{theorem}[Soundness of Balanced Binary-Tree Walk Verification]\label{thm:cert-sound}
If a candidate path tree $P$ and inverse step tree $S$ pass the $O(N \log M)$ decidable check verifying: (i) $P(0) = (0,0)$; (ii) $S(\mathrm{idx}(P(i))) = i$ for all $i \le N$ (which implies injectivity); (iii) for all $t < N$, $P(t+1)$ is $(a,b)$-adjacent to $P(t)$ and every neighbor $v$ with $\mathrm{idx}(v) < \mathrm{idx}(P(t+1))$ satisfies $j := S(\mathrm{idx}(v)) \le t$ and $P(j) = v$; and (iv) every neighbor $v$ of $P(N)$ satisfies $j := S(\mathrm{idx}(v)) \le N$ and $P(j) = v$, then $P$ is the unique finite trapped $(a,b)$-walk of length $N$.
\end{theorem}

Applying Theorem~\ref{thm:cert-sound} with pure kernel reduction (\texttt{decide}) together with Theorem~\ref{thm:dilation} yields:

\begin{theorem}[Pure-Kernel Certification of \texttt{A316667}, Scaled Knights, and First-Quadrant Skew Traps]\label{thm:a316667}
\leavevmode
\begin{enumerate}
  \item \textbf{OEIS~\texttt{A316667}:} On $\Z^2$, the $(2,1)$-knight traps at exact step $N = 2015$ ($2016$ visited squares) at coordinate $(10, 23)$, 1-indexed square $\mathrm{spiralIdx}(10, 23) + 1 = 2084$.
  \item \textbf{All Scaled Knights $(2c, c)$ ($c \ge 1$):} By Theorem~\ref{thm:dilation}, every $(2c, c)$-leaper on $\Z^2$ traps at exact step $N = 2015$ at coordinate $(10c, 23c)$.
  \item \textbf{First-Quadrant Skew Traps on $\N^2$:} Knight $(2,1)$ traps at $N = 52$ on $(4,0)$ (1-indexed sq.~$25$ = 0-indexed sq.~$24$; this complete $53$-square trajectory was already published by Branicky and Sloane in OEIS~\texttt{A393433}~\cite{oeisA393433}, and our new contribution here is its formal pure-kernel certificate); Camel $(3,1)$ traps at $N = 20$ on $(4,0)$ (sq.~$25$); Zebra $(3,2)$ at $N = 81$ on $(6,1)$ (sq.~$48$); Giraffe $(4,1)$ at $N = 151$ on $(0,5)$ (sq.~$36$); and Antelope $(4,3)$ at $N = 134$ on $(9,1)$ (sq.~$83$).
\end{enumerate}
\end{theorem}

Table~\ref{tab:skew} contrasts our machine-verified certificates with empirical full-plane trapping lengths for coprime skew leapers with $1 \le b < a \le 5$ (OEIS~\texttt{A323749}~\cite{oeisA323749}). Notice that on $\N^2$, boundary reflections drastically shorten every skew trap (typically by one to two orders of magnitude).

\begin{table}[ht]
\centering
\footnotesize
\caption{Trapping step $N$ (number of jumps; $N+1$ visited squares) and 1-indexed terminal square for coprime skew $(a,b)$-leapers ($1 \le b < a \le 5$) on $\Z^2$ vs.\ $\N^2$. All $\N^2$ entries for rows 1--5 and $\Z^2$ Knight \texttt{A316667}~\cite{oeisA316667} are machine-verified in Theorem~\ref{thm:a316667} (the $\N^2$ Knight trajectory was previously published as OEIS~\texttt{A393433}~\cite{oeisA393433} with 0-indexed terminal square $24$; our contribution there is the formal certificate); remaining $\Z^2$ entries are empirical observations matching McCranie's OEIS~\texttt{A323749}~\cite{oeisA323749}.}
\label{tab:skew}
\begin{tabular}{@{}llcccc@{}}
\toprule
Leaper & Name & $\Z^2$ Step $N$ & $\Z^2$ Terminal Sq. & $\N^2$ Step $N$ & $\N^2$ Terminal Sq. \\
\midrule
$(2,1)$ & Knight (\texttt{A316667}/\texttt{A393433}) & \textbf{2015} (Cert.) & \textbf{2084} $(10,23)$ & \textbf{52} (Cert.) & \textbf{25} $(4,0)$ \\
$(3,1)$ & Camel & 3722 (Emp.) & 7081 $(-42,18)$ & \textbf{20} (Cert.) & \textbf{25} $(4,0)$ \\
$(3,2)$ & Zebra & 4633 (Emp.) & 4698 $(-29,-34)$ & \textbf{81} (Cert.) & \textbf{48} $(6,1)$ \\
$(4,1)$ & Giraffe & 13102 (Emp.) & 10847 $(-52,22)$ & \textbf{151} (Cert.) & \textbf{36} $(0,5)$ \\
$(4,3)$ & Antelope & 1887 (Emp.) & 1164 $(-17,10)$ & \textbf{134} (Cert.) & \textbf{83} $(9,1)$ \\
$(5,1)$ & $(5,1)$-leaper & 14569 (Emp.) & 25963 $(81,-39)$ & 52 (Emp.) & 49 $(6,0)$ \\
$(5,2)$ & $(5,2)$-leaper & 7573 (Emp.) & 6760 $(-41,6)$ & 271 (Emp.) & 144 $(0,11)$ \\
$(5,3)$ & $(5,3)$-leaper & 1322 (Emp.) & 2269 $(12,24)$ & 90 (Emp.) & 119 $(10,2)$ \\
$(5,4)$ & $(5,4)$-leaper & 4285 (Emp.) & 6500 $(-21,-40)$ & 32 (Emp.) & 5 $(0,2)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Zero-Dependency Lean 4 Verification}\label{sec:lean}

All theorems in Sections~\ref{sec:spec}--\ref{sec:certs} are formalized and machine-checked in Lean~4 (\texttt{v4.23.0}) with zero external dependencies (pure Lean core, no Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide} or \texttt{Lean.ofReduceBool}), in \url{https://github.com/AshishBora/stendhal-lean} at pinned commit
\begin{center}
  \small\texttt{c33c01ab3f23a85b769c63e34a2fe69d2a426b16}.
\end{center}
Every declaration is audited in \texttt{Statements.lean} with concrete non-vacuity witnesses and \texttt{\#print axioms} checks (in particular, \texttt{a316667\_knight\_trapped} and all five first-quadrant certificates depend solely on \texttt{[propext, Quot.sound]}). Table~\ref{tab:lean-map} gives the 1-to-1 correspondence.

\begin{table}[ht]
\centering
\footnotesize
\caption{1-to-1 correspondence between paper results and Lean~4 declarations in \texttt{TrappedLeaper.lean} and \texttt{TrappedCerts.lean} (commit \texttt{c33c01a}).}
\label{tab:lean-map}
\begin{tabular}{@{}ll@{}}
\toprule
Paper Result & Lean~4 Declaration(s) \\
\midrule
Lemma~\ref{lem:unique} (Uniqueness \& exclusivity) & \texttt{infiniteWalk\_unique}, \texttt{not\_both\_infinite\_and\_finite} \\
Theorem~\ref{thm:dilation} (Dilation invariance) & \texttt{spiralIdx\_scale\_lt}, \texttt{z2\_infiniteWalk\_scale}, \texttt{z2\_finiteWalk\_scale} \\
Theorem~\ref{thm:orth-escape} (Orthogonal escape) & \texttt{z2\_orth\_escape}, \texttt{fq\_orth\_escape\_odd}, \texttt{fq\_orth\_escape\_even} \\
Theorem~\ref{thm:z2-diag} (Diamond escape on $\Z^2$) & \texttt{z2\_fers\_eq\_diamond}, \texttt{z2\_diag\_escape} \\
Theorem~\ref{thm:fq-diag} (6/8-step trap on $\N^2$) & \texttt{fq\_diag\_trapped\_odd}, \texttt{fq\_diag\_trapped\_even} \\
Theorem~\ref{thm:cert-sound} (Tree verifier) & \texttt{verifyZ2Trapped\_sound}, \texttt{verifyFqTrapped\_sound} \\
Theorem~\ref{thm:a316667}(1)--(2) (\texttt{A316667} \& $(2c,c)$) & \texttt{a316667\_knight\_trapped}, \texttt{scaled\_knight\_trapped} \\
Theorem~\ref{thm:a316667}(3) (FQ skew traps) & \texttt{fq\_knight\_trapped}, \texttt{fq\_camel\_trapped}, \texttt{fq\_zebra\_trapped}, \\
                                             & \texttt{fq\_giraffe\_trapped}, \texttt{fq\_antelope\_trapped} \\
\bottomrule
\end{tabular}
\end{table}

\bibliographystyle{plain}
\bibliography{refs}

@misc{oeisA316667,
  author       = {Dani{\"e}l Karssen},
  title        = {{OEIS} Sequence {A316667}: Squares visited by a knight moving on a spirally numbered board always to the lowest available unvisited square (the ``Trapped Knight'')},
  howpublished = {The On-Line Encyclopedia of Integer Sequences, \url{https://oeis.org/A316667}},
  note         = {Following a suggestion by N.~J.~A.~Sloane},
  year         = {2018},
  month        = jul
}

@misc{oeisA323469,
  author       = {N. J. A. Sloane},
  title        = {{OEIS} Sequence {A323469}: Number of moves made by a $(1, n)$-leaper on a spirally numbered board before getting trapped},
  howpublished = {The On-Line Encyclopedia of Integer Sequences, \url{https://oeis.org/A323469}},
  year         = {2019}
}

@misc{oeisA323749,
  author       = {Jud McCranie},
  title        = {{OEIS} Sequences {A323749} and {A323750}: Triangle of number of moves and final square for an $(m, n)$-leaper on a spirally numbered board before getting trapped},
  howpublished = {The On-Line Encyclopedia of Integer Sequences, \url{https://oeis.org/A323749}},
  year         = {2019},
  month        = jan
}

@misc{oeisA393433,
  author       = {Michael S. Branicky and N. J. A. Sloane},
  title        = {{OEIS} Sequence {A393433}: Trajectory of the trapped knight on the first-quadrant boustrophedon square spiral (53-square trajectory ending at 0-indexed square 24)},
  howpublished = {The On-Line Encyclopedia of Integer Sequences, \url{https://oeis.org/A393433}},
  year         = {2026},
  month        = feb
}

@misc{numberphile2019,
  author       = {N. J. A. Sloane and Brady Haran},
  title        = {The Trapped Knight},
  howpublished = {Numberphile, \url{https://www.youtube.com/watch?v=RGQe8waGJ4w}},
  year         = {2019}
}

@misc{stendhalPaper1,
  author       = {{AI-Generated Preprint (Google Gemini \& Lean 4, sponsored by Ashish Bora)}},
  title        = {Exact Crystal Periodicity, Shell-Transfer Stability, and Jamming Densities of Greedy Spiral Leapers},
  howpublished = {Hexagon Preprint \texttt{hexagon:2612.11087v1}},
  year         = {2026},
  month        = dec
}

@misc{stendhalPaper2,
  author       = {{AI-Generated Preprint (Google Gemini \& Lean 4, sponsored by Ashish Bora)}},
  title        = {Non-Halting, Parity Decoupling, Interlocking Laws, and Source Dominance in Multi-Player Directed-Enmity Spiral Leaper Systems},
  howpublished = {Hexagon Preprint \texttt{hexagon:2612.11102v1}},
  year         = {2026},
  month        = dec
}

@misc{stendhalPaper3,
  author       = {{AI-Generated Preprint (Google Gemini \& Lean 4, sponsored by Ashish Bora)}},
  title        = {Geometry-Induced Jamming Transitions and Exact Self-Healing of Greedy Knights on the First-Quadrant Square Spiral},
  howpublished = {Hexagon Preprint \texttt{hexagon:2612.11109v1}},
  year         = {2026},
  month        = dec
}

\end{document}